\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,mathrsfs,microtype}
\usepackage[margin=1.13in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Yan-cheng Lin},pdfdisplaydoctitle=true,pdftitle={When Removable Bases Form a Matroid}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\title[When Removable Bases Form a Matroid]{When Removable Bases Form a Matroid}
\author{Yan-cheng Lin}
\address{Anhui University of Chinese Medicine, China (present affiliation)}
\email{lin522026298@outlook.com}
\urladdr{https://orcid.org/0009-0000-8474-1268}
\date{December 13, 2026}
\subjclass[2020]{Primary 05B35; Secondary 52B40, 05C15}
\keywords{Matroid base polytope, complementary bases, laminar families, equitable partitions, rainbow bases}
\begin{document}
\begin{abstract}
Given a multiset partitionable into $m$ bases of a finite matroid, call
a basis removable if deleting it leaves a partition into $m-1$ bases.
We characterize the matroids for which the removable bases always form
the bases of a matroid on the labelled copies. It suffices to test $m=2$.
The criterion is that, in each connected component, the bipartitions
of the ground set defined by facets of the base polytope are pairwise
compatible. Crossing facets give two bases witnessing an exchange
failure. In the compatible case a laminar family of lower and upper
bounds describes every removal, and any colouring can be balanced
simultaneously across all parts.
\end{abstract}
\maketitle

\section{Which basis can we take first?}

Suppose a graph is the union of two edge-disjoint spanning trees.
Choosing the first tree leaves the second one no freedom. Even on $K_4$
the possible first trees have an unexpected property. They are exactly
the spanning paths, and they fail the basis exchange axiom. To see
this, write $ij$ for the edge joining $i$ and $j$ and take
\[
 A=\{24,12,34\},\qquad B=\{24,14,13\}.
\]
To replace $13$ in $B$ by an edge of $A\setminus B$, one can either
insert $12$, forming a triangle, or insert $34$, forming a star whose
complement is a triangle.

We give a criterion for this phenomenon using two rank inequalities.
The proof will explain the two triangles in the example.

Let $M$ be a finite matroid on $E$ of rank $r$, with rank function
$r_M$. A multiset of elements of $E$ will be given by a finite set $S$
of labels and a map $\pi\colon S\to E$. A basis on $S$ is a set of
labels mapped bijectively onto a basis of $M$. In particular, different
occurrences of the same element are distinguishable. Suppose that $S$
has a partition into $m\geq 1$ bases. A basis $B\subseteq S$ is
\emph{removable} if $S\setminus B$ has a partition into $m-1$ bases.
Write $\mathcal R_m(S)$ for this nonempty family. For $m=2$ these are
the bases whose complements are also bases.

For a connected component $D$ of $M$, work in the restriction $M|D$.
A \emph{flacet} is a nonempty proper flat $F\subset D$ whose rank
inequality defines a facet of the base polytope. Two bipartitions
$\{F,D\setminus F\}$ and $\{G,D\setminus G\}$ are \emph{compatible}
if at least one of
\begin{equation}\label{eq:four}
 F\cap G,\quad G\setminus F,\quad F\setminus G,\quad
 D\setminus(F\cup G)
\end{equation}
is empty. Otherwise they \emph{cross}. A facet given by a coordinate
bound yields a singleton side, which is compatible with every bipartition.

\begin{theorem}\label{th:criterion}
For a finite matroid $M$, the following conditions are equivalent.
\begin{enumerate}
\item For every $m\geq 1$ and every $S$ partitionable into $m$ bases,
$\mathcal R_m(S)$ is the set of bases of a matroid on $S$.
\item The assertion in (1) holds for $m=2$.
\item In each connected component the bipartitions defined by its
flacets are pairwise compatible.
\end{enumerate}
In (2) it suffices to allow at most two occurrences of each element.
\end{theorem}

The compatibility in the theorem concerns the four sets
in~\eqref{eq:four}. Compatibility of hyperplane splits of a hypersimplex,
as in Joswig and Schr\"oter~\cite{JS}, is a different condition.
Our positive direction uses a laminar family, meaning that two of
its members are disjoint or one contains the other. In the usual
presentation of a laminar matroid one imposes upper bounds on the
members of such a family~\cite{FO}. Here the choice of a side of each
bipartition naturally introduces lower bounds as well.

The distinction between a single chosen basis and a complete partition
also arises in rainbow basis problems. If the labels have $r$ colours
of size $m$ each, one wants a partition into $m$ bases meeting every
colour once. At $m=r$, when the colour classes themselves are bases,
this is Rota's basis problem. In Section~\ref{sec:balance} we derive
a simultaneous balancing result for arbitrary colour sizes, including
a criterion for completing a prescribed list of rainbow bases.

\section{Compatible bipartitions}

A partition into bases restricts to a partition into bases in each
connected component. Conversely we may order the parts in the components
arbitrarily and unite parts with the same index. The same argument,
placing a designated part first, applies to removability. Thus the
removable family is the product of the component families. Basis
exchange holds in this product exactly when it holds in each factor.
A witness in a single component can be extended to the other components
by taking $m$ copies of one basis in each. Loops never occur in $S$,
and the assertion for a single coloop is immediate. We henceforth
work in a connected matroid with at least two elements.

\begin{lemma}\label{lem:lam}
Assume condition (3). There is a laminar family $\mathcal L$ on $E$,
containing $E$ and all singletons, and integer bounds $l_A,u_A$
for $A\in\mathcal L$ with $l_E=u_E=r$, such that the bases on
any $S$ are exactly the sets $B\subseteq S$ satisfying
\begin{equation}\label{eq:bounds}
 l_A\leq |B\cap S_A|\leq u_A\qquad(A\in\mathcal L),
 \qquad S_A=\pi^{-1}(A).
\end{equation}
\end{lemma}

\begin{proof}
The base polytope is the convex hull of the indicators of bases.
In its affine hull $x(E)=r$ it is described by the coordinate bounds
$0\leq x_e\leq1$ and the rank bounds $x(F)\leq r_M(F)$ for flacets,
where $x(F)=\sum_{e\in F}x_e$~\cite[Propositions 2.3 and 2.6]{FS}.
Fix $e_0\in E$. For each flacet keep the side avoiding $e_0$.
If this is $E\setminus F$, use the equivalent lower bound
$x(E\setminus F)\geq r-r_M(F)$. The selected sides form a laminar
family since their common exterior contains $e_0$. Adjoin $E$ and
all singletons, combine bounds on repeated sets, and supply trivial
bounds $0$ and $r$ where necessary.

For any $B$ satisfying \eqref{eq:bounds}, the vector
$x_e=|B\cap\pi^{-1}(e)|$ is a zero-one point of the base polytope.
Every zero-one vector in a convex combination of zero-one vectors
equals each vector used with positive weight. Hence $x$ is a basis
indicator. The converse follows directly from the inequalities.
\end{proof}

\begin{lemma}\label{lem:round}
In the setting of Lemma~\ref{lem:lam}, a set of labels $S$ partitions
into $m$ bases if and only if
\[
 m l_A\leq |S_A|\leq m u_A\qquad(A\in\mathcal L).
\]
\end{lemma}
\begin{proof}
Necessity follows by summation. For the other direction, order the
labels so that every $S_A$ is an interval. Such an ordering is obtained
by visiting the leaves of the inclusion tree of $\mathcal L$ in order,
keeping all copies of each element together. Deal the labels cyclically
into $m$ parts. Each part receives either $\lfloor |S_A|/m\rfloor$
or $\lceil |S_A|/m\rceil$ labels of $S_A$. Both numbers lie within
the required bounds.
\end{proof}

Consequently $B$ is removable exactly when it meets the bounds
\begin{equation}\label{eq:tighten}
\begin{aligned}
 l'_A&=\max\{l_A,\,|S_A|-(m-1)u_A\},\\
 u'_A&=\min\{u_A,\,|S_A|-(m-1)l_A\}.
\end{aligned}
\end{equation}
For $m=1$ these require $B=S$. The sets remain laminar after passage
to the labels.

\begin{lemma}\label{lem:exchange}
Any nonempty family of subsets specified by lower and upper integer
bounds on a laminar family, with a fixed total size, satisfies basis
exchange.
\end{lemma}
\begin{proof}
Include the ground set with its required total. Take feasible sets
$P,Q$ and $e\in P\setminus Q$. Let $A$ be the smallest set containing
$e$ on which $P$ attains the lower bound. Among sets contained in $A$
that avoid $e$ and on which $P$ attains the upper bound, take the
maximal ones. They are disjoint. Each contains at most as many elements
of $Q$ as of $P$, while $A$ contains at least as many elements of $Q$
as of $P$. Outside these maximal sets but in $A$ there is therefore
an $f\in Q\setminus P$, since $e$ is there.

Replacing $e$ by $f$ respects every tight lower bound containing $e$.
Any upper-tight set containing $f$ and avoiding $e$ would lie in $A$
by laminarity, contrary to the choice of $f$. All other bounds survive
because they have at least one unit of slack or do not change in the
adverse direction.
\end{proof}

Applying Lemma~\ref{lem:exchange} to \eqref{eq:tighten} proves
(3)$\Rightarrow$(1) in Theorem~\ref{th:criterion}.
The implication (1)$\Rightarrow$(2) is immediate.

\section{An exchange failure from crossing facets}

We use two elementary facts. In a connected matroid any two distinct
elements $a,b$ lie on a common circuit. Extending the circuit with $a$
removed to a basis, then deleting $b$, gives a set $I$ for which
$I+a$ and $I+b$ are bases. Here $I+a$ means $I\cup\{a\}$.
Also, the union of a basis of $M|F$ and a basis of $M/F$ is a basis
of $M$. The first fact will choose alternatives in each of two minors,
and the second will combine them.

\begin{proof}[Proof of (2)$\Rightarrow$(3)]
Suppose the flacets $F,G$ cross. Choose one element of each of the
four sets in \eqref{eq:four}, respectively
\[
 u\in F\cap G,\quad v\in G\setminus F,\quad
 w\in F\setminus G,\quad q\in E\setminus(F\cup G).
\]
Both the restriction to a flacet and the contraction by it are
connected~\cite[Proposition~2.6]{FS}. In $M|G$ choose a common
completion for $u,v$, and in $M/G$ one for $w,q$.
Their union $C$ has size $r-2$, avoids all four elements, and satisfies
\[
 |C\cap G|=r_M(G)-1,\qquad
 C+i+j\text{ is a basis for all }i\in\{u,v\},\ j\in\{w,q\}.
\]
Interchange the roles of the flacets. Using $M|F$ and $M/F$ gives a
set $X$ of size $r-2$, also avoiding the four elements, with
\[
 |X\cap F|=r_M(F)-1,\qquad
 X+i+j\text{ is a basis for all }i\in\{u,w\},\ j\in\{v,q\}.
\]

Form $S$ from one copy each of $u,v,w,q$ and labelled copies of $C$
and $X$. An element common to $C$ and $X$ has two separate labels.
Each row of the following table partitions $S$ into two bases.
\[
\begin{array}{c|c}
 \text{first basis}&\text{complement}\\ \hline
 A=C+u+q & X+v+w\\
 B=C+v+w & X+u+q
\end{array}
\]
Both $A$ and $B$ are removable. Now remove $w$ from $B$. Inserting
$u$ puts $r_M(G)+1$ elements of $G$ in the first set. Inserting $q$
puts $r_M(F)+1$ elements of $F$ in its complement. These are all the
choices in $A\setminus B$, contradicting basis exchange. In the
opening example the two flats are the triangles on $\{1,2,3\}$ and
$\{1,2,4\}$, with $C=\{24\}$ and $X=\{23\}$.
\end{proof}

\section{Balancing every colour}\label{sec:balance}

Akrami, Liu, Raj and V\'egh~\cite{ALRV} proved that in an arbitrary
matroid a prescribed subset can be split as evenly as possible across
a partition into bases. In the class characterized here one can do
this simultaneously for all classes of a colouring. The same argument
works for a second laminar family.

\begin{corollary}\label{cor:balance}
Suppose $M$ satisfies Theorem~\ref{th:criterion}(3) and $S$ partitions
into $m$ bases. For every laminar family $\mathcal H$ of subsets of
the labels, there is a partition into bases $B_1,\ldots,B_m$ with
\[
 |B_i\cap H|\in\{\lfloor |H|/m\rfloor,\lceil |H|/m\rceil\}
 \qquad (H\in\mathcal H,\ 1\leq i\leq m).
\]
\end{corollary}
\begin{proof}
Use the family in Lemma~\ref{lem:lam} on each component, with component
totals fixed, and add $S$ itself. Discard empty sets and combine bounds
on equal sets. For the first basis impose the bounds
\eqref{eq:tighten} on this family, and the displayed bounds on
$\mathcal H$. The vector giving weight $1/m$ to every label satisfies
both sets of constraints.

Here is the integral rounding argument. Complete both laminar families
to inclusion trees with root $S$ and singleton leaves, with trivial
bounds where needed. Direct the first tree downwards and the second
upwards. Join the two copies of each singleton by a unit-capacity arc
from the first tree to the second. Give each tree edge the bounds for
the set below it in the rooted tree. Send $r$ units between the two
roots. The fractional weights just described give a feasible flow.
Integral flow with integer bounds selects a set of labels satisfying
both families. The case $|S|\leq1$ is immediate.

The selected set is removable. If $|H|=am+b$ with $0\leq b<m$, removing
$a$ or $a+1$ labels leaves an average between $a$ and $a+1$ whenever
$m>1$ and the chosen number is allowed. Induction on $m$ finishes
the proof.
\end{proof}

In particular, colour the labels so that each colour occurs at most
$m$ times. Every basis in the resulting partition is rainbow. Thus
any fixed list of disjoint rainbow bases extends to a full rainbow
partition precisely when the remaining labels admit an ordinary
partition into the required number of bases and no remaining colour
occurs more often than that number. This criterion can be tested
without enumerating the flacets, by the matroid partition theorem
of Edmonds~\cite{Edm}.

\begin{example}
Let the elements be the leaves of a rooted tree and bound, at each
vertex, the number of leaves of a basis in its subtree. Suppose
a partition into $m$ bases is available. A second tree may describe
an entirely different way of grouping the leaves, for instance by
their colours and then by groups of colours. The flow in the proof
balances all subtrees of the second tree at once while respecting
the bounds of the first. If both trees are supplied explicitly,
the construction needs at most $m-1$ integral flows.
\end{example}

\par\medskip\begingroup\hyphenpenalty=10000\noindent\textbf{AI assistance.} GPT-series agents (OpenAI Codex) provided assistance. The author is responsible for the manuscript and accompanying code.\par\endgroup


\begin{thebibliography}{9}
\bibitem{ALRV}
H. Akrami, S. Liu, R. Raj and L. A. V\'egh,
\emph{Matroids are equitable}, \href{https://arxiv.org/abs/2507.12100}{arXiv:2507.12100}.
\bibitem{Edm}
J. Edmonds, \emph{Minimum partition of a matroid into independent
subsets}, J. Res. Nat. Bur. Standards Sect. B \textbf{69B} (1965), 67--72.
\bibitem{FS}
E. M. Feichtner and B. Sturmfels,
\emph{Matroid polytopes, nested sets and Bergman fans},
Portugal. Math. (N.S.) \textbf{62} (2005), 437--468.
\bibitem{FO}
T. Fife and J. Oxley, \emph{Laminar matroids},
\href{https://arxiv.org/abs/1606.08354}{arXiv:1606.08354}.
\bibitem{JS}
M. Joswig and B. Schr\"oter, \emph{Matroids from hypersimplex splits},
\href{https://doi.org/10.1016/j.jcta.2017.05.001}{doi:10.1016/j.jcta.2017.05.001}.
\end{thebibliography}
\end{document}